\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks,unicode]{hyperref}
\begin{document}
\begin{center}
{\LARGE\bfseries Likelihood-tilt sensitivity of moment-constrained divergence projections on three points\par}
\medskip
{\large Etsuo Kato}
\end{center}
\begin{abstract}
We study the log odds of divergence projections under exponential tilts on three sites with one fixed mean. For exact minimizers under two-sided curvature bounds, we characterize when oscillation on distant negative unit intervals vanishes uniformly over feasible anchors. Two conditions are necessary and sufficient. The generator must agree with scaled relative entropy up to an affine term on $[d,\infty)$, where $d$ is the supremum of the feasible middle mass. The exponential of the generator derivative must be regularly varying at zero with index equal to the scale coefficient. The endpoint is sharp even under a common integrable derivative bound in both directions. We separate vanishing oscillation from bounded orbit variation and show that arbitrarily small uniform derivatives allow linear error growth along a sequence on every orbit. We also give residual and objective-gap bounds for approximate solvers.
\end{abstract}
\section{The projection and its response to tilts}

A likelihood factor whose logarithm is affine in a constrained statistic adds a constant to the relative-entropy objective on the feasible set. How much can the optimizer of a different objective move in response to this factor? Even a small derivative at every input may accumulate over a long sequence of tilts.

The geometry of relative-entropy minimization is classical \cite{C}. Bec, Le Corre and Garivier \cite{BLG} study when projection onto a reconstruction family matches moments. Kato \cite{K} fixes one three-point constraint and studies agreement of minimizers and objective gaps. Kato \cite{KI2} allows a linear reward and bounds the generator error given a uniform bound on the log-odds error of fitted choices. Here we study how variation along tilts can supply such a bound and when local sensitivity fails to do so.

Bissiri and Walker \cite{BW} study coherent belief updating through loss minimization. Vecer \cite{V} studies changes of numeraire with a fixed physical law $P$ and an optimized martingale measure $Q$. The invariant orientation there is $D_{\rm KL}(P\Vert Q)$. Here we tilt the reference $p$ and minimize $D_{\rm KL}(q\Vert p)$ over $q$. Local sensitivity in variational Bayes \cite{GBJ}, posterior constraints \cite{G} and alternative objectives \cite{W} motivate the question. Our conclusions concern a one-dimensional feasible slice. They do not cover approximations that violate its mean constraint.

Translate the middle site to zero and, if necessary, reflect the sites and mean. Write
\begin{equation*}
s=(-a,0,b),\quad a,b>0,\quad 0\le m<b,\quad
\lambda=\frac b{a+b},\quad \rho=\frac a{a+b},\quad r=m/b,\quad d=1-r.
\end{equation*}
Every positive law of mean $m$ has the form
\begin{equation*}
q(t)=(\lambda t,d-t,r+\rho t),\qquad 0<t<d.
\end{equation*}
Set $L(t)=\log(t/(d-t))=\log(q_-(t)/q_0(t))-\log\lambda$ and $W(t)=1/L'(t)=t(d-t)/d$. Define $(T_u p)_i=p_i e^{us_i}/\sum_jp_j e^{us_j}$. Each positive reference has a unique representation
\begin{equation*}
p=T_u q(t_*(p)),\qquad
q(t_*(p))=\arg\min_{0<w<d}D_{\rm KL}(q(w)\Vert p).
\end{equation*}
Indeed the tilted mean has strictly positive derivative equal to the tilted variance and ranges from $-a$ to $b$. Tilting back to mean $m$ thus gives a unique law. Its log ratio to $p$ is affine in $s$, so the objective difference from its minimum is $D_{\rm KL}(q(w)\Vert q(t_*))$. In particular $t_*$ is constant along the orbit.

For any feasible solver $R(p)=q(t_R(p))$ put
\begin{equation*}
g_t(u)=L(t_R(T_u q(t))),\qquad E_t(u)=g_t(u)-L(t).
\tag{1}
\end{equation*}
We suppress the reference argument when it is fixed. The input $q(t)$ at $u=0$ is the anchor.

\textbf{Relation to exact invariance.} The tilt parameter $g$ of \cite{J} is denoted by $u$ here. For a selector minimizing a common finite convex $f$-divergence and fixing feasible inputs, exact anchored invariance means $E_t(u)=0$ at every tested pair. In the normalization $m\ge0$, testing all anchors and a dense set of negative tilts forces a nonnegative multiple of relative entropy globally \cite[Theorem 1]{J}. That implication uses \cite[Corollary 3]{K}. Under the smoothness and curvature assumptions of Section 3, we instead compare nearby outputs far along the orbit. Theorem 3 characterizes the generators for which the oscillation of the fitted log odds vanishes uniformly over anchors on distant negative unit intervals.

\section{From orbit variation to generator error}

\textbf{Theorem 1 (one-sided variation).} Suppose $|E_t(0)|\le A$ and each $g_t$ is locally absolutely continuous. For $I_-=(-\infty,0]$ and $I_+=[0,\infty)$ define
\begin{equation*}
\Xi_\pm=\sup_{0<t<d}\int_{I_\pm}|g_t'(\tau)|\,d\tau.
\end{equation*}
On either side separately,
\begin{equation*}
|E_t(u)|\le A+\left|\int_0^u |g_t'(\tau)|\,d\tau\right|
\le A+\Xi_\pm,\qquad u\in I_\pm.
\tag{2}
\end{equation*}

\textbf{Proof.} Integrate $g_t'$ from zero and use the triangle inequality. $\square$

A common integrable bound $|g_t'|\le k$ suffices. Section 3 shows why taking the supremum after integration matters. A constant bound $\delta_*$ gives $A+\delta_* U$ on $|u|\le U$. Absolute continuity excludes singular variation invisible to the derivative.

For $f(1)=0$ and $f\in C^2(0,\infty)$ write
\begin{equation*}
F_p(w)=D_f(q(w)\Vert p)=\sum_i p_i f(q_i(w)/p_i),\qquad v=q'=(\lambda,-1,\rho).
\end{equation*}
If $0\le\mu\le zf''(z)\le H<\infty$ for all $z>0$, then
\begin{equation*}
\mu\lambda L'(w)\le F_p''(w)
=\sum_i\frac{v_i^2}{p_i}f''(q_i(w)/p_i)\le H L'(w).
\tag{3}
\end{equation*}
To verify (3), use $\sum_i v_i^2/q_i(w)=\lambda/w+1/(d-w)+\rho^2/(r+\rho w)$. Dropping the last term gives the lower estimate and bounding it by $\rho/w$ gives the upper one. The upper bound in (3) also appears in \cite[equation (2)]{KI2}.

For $\mu>0$, integrating (3) shows that $F_p'$ tends to opposite infinities at the endpoints. Its unique zero defines the exact solver $S(p)=q(t_S(p))$, which fixes each anchor.

\textbf{Stationarity estimate used below.} In our coordinates \cite[Lemma 2 and Theorem 5]{K} give the following implication. For a finite convex $C^1$ generator with $f(1)=0$, assume $|F_p'(t_*)|\le\eta$ whenever $p=T_u q(t_*)$, $u<0$, $0<t_*<T$, for some $0<T\le d$. These references have mean below $m$, so the correcting tilt is upward. With $h(x)=f'(e^x)-f'(1)$, there exists $c\ge0$ such that
\begin{equation*}
|h(x)-cx|\le C_m\eta\quad(x\in\mathbb R),\qquad
C_m=\begin{cases}
\max\{2,(1+2\rho)/\lambda\},&m=0,\\
(3+2\rho)/\lambda,&m>0.
\end{cases}
\end{equation*}
Indeed, writing $\theta=-u$ and $\kappa=\log\sum_iq_i(t_*)e^{-\theta s_i}$, the tested derivative is $\lambda h(\kappa-a\theta)+\rho h(\kappa+b\theta)-h(\kappa)$, exactly the defect of \cite[Lemma 2]{K}. The constant depends on the spacings through $\lambda,\rho$.

\textbf{Proposition 2 (generator estimate).} Assume the generator bounds of (3) with $\mu=0$. Let $S$ select interior minima on the full slice. Suppose $R$ is feasible, each $g_t$ is locally absolutely continuous, $|E_t(0)|\le A$ for every $t$, $\xi_-=A+\Xi_-<\infty$ and
\begin{equation*}
|L(t_S(p))-L(t_R(p))|\le B
\quad(p=T_uq(t),\ 0<t<d,\ u<0).
\tag{4}
\end{equation*}
Then for some $c\ge0$ and $\beta=f'(1)-c$,
\begin{equation*}
|f(z)-cz\log z-\beta(z-1)|\le C_m H(\xi_-+B)|z-1|,\qquad z>0.
\end{equation*}

\textbf{Proof.} For $p=T_uq(t)$ with $u<0$, we have $t_*=t$. Theorem 1 and (4) give
\begin{equation*}
|L(t_S)-L(t_*)|
\le |L(t_S)-L(t_R)|+|E_t(u)|
\le B+\xi_- .
\end{equation*}
This is the log-odds hypothesis of \cite[Theorem 1]{KI2} with $T=d$ and $\xi=B+\xi_-$. The references here are exactly those of mean below $m$. With reward contrast $K=0$, the generator estimate in \cite[equations (3)–(4)]{KI2} gives the stated bound.

For completeness, $F_p'(t_S)=0$ and (3) give $|F_p'(t_*)|\le H|L(t_*)-L(t_S)|\le H(B+\xi_-)$. Convexity follows from $zf''(z)\ge0$. Apply the stationarity estimate above with $T=d$ and integrate the resulting bound on $h(\log z)-c\log z$ from 1 to $z$. $\square$

\section{Characterizing vanishing oscillation far along the orbit}

Assume $0<\mu\le zf''(z)\le H$ and $R=S$. For $p=T_uq(t)$, put $w=L^{-1}(y)$ and
\begin{equation*}
X_i(u)=\log\sum_jq_j(t)e^{us_j}-us_i,\quad
x_i=X_i(u)+\log\frac{q_i(w)}{q_i(t)},\quad
\Phi(y,u)=F_p'(w)=\sum_i v_i h(x_i).
\end{equation*}
Here $h(x)=f'(e^x)-f'(1)$, so $\mu\le h'\le H$. By (3), $\mu\lambda\le\Phi_y\le H$. Also $X_i'=\mathbb E_p s-s_i$ and $\sum_i v_i X_i'=0$. The implicit function theorem at $\Phi(g_t(u),u)=0$ gives
\begin{equation*}
g_t'=-\Phi_u/\Phi_y,\qquad |g_t'|\le 2H(a+b)/(\mu\lambda).
\end{equation*}

For $\theta\ge0$ write $Y_i(\theta)=X_i(-\theta)$, $z_0=\log d$ and $K_\theta=\log(d+r e^{-b\theta})$. The dependence of $Y_i$ on the anchor $t$ is implicit. We will use
\begin{equation*}
\begin{aligned}
e^{Y_0(\theta)}&=e^{K_\theta}+t(\lambda e^{a\theta}+\rho e^{-b\theta}-1)\ge d,\\
e^{Y_-(\theta)}&=\lambda t+(d-t)e^{-a\theta}+(r+\rho t)e^{-(a+b)\theta},\\
Y_-(\theta)&=Y_0(\theta)-a\theta,\qquad Y_+(\theta)=Y_0(\theta)+b\theta .
\end{aligned}
\tag{5}
\end{equation*}
The inequality follows by convexity since $\lambda a=\rho b$. In particular $Y_-$ is nonincreasing, $\lambda t\le e^{Y_-}\le\min\{1,\lambda t+e^{-a\theta}\}$ and $\sum_i v_iY_i=0$.

\textbf{Theorem 3 (characterization on the negative half-orbit).} For the exact solver under the preceding curvature bounds, define
\begin{equation*}
\Omega(U)=\sup_{0<t<d}\ \sup_{\theta,\theta'\in[U,U+1]}
|g_t(-\theta)-g_t(-\theta')|.
\end{equation*}
Then $\Omega(U)\to0$ as $U\to\infty$ if and only if there is a $c\in[\mu,H]$ for which both conditions below hold.

\textbf{Half-line agreement.} The generator satisfies
\begin{equation*}
f(z)=cz\log z+(f'(1)-c)(z-1)\qquad(z\ge d).
\tag{6}
\end{equation*}

\textbf{Tail condition.} The residual $\varphi(x)=h(x)-cx$ satisfies
\begin{equation*}
V(X)=\sup_{\substack{x,x'\le-X\\|x-x'|\le1}}
|\varphi(x)-\varphi(x')|\longrightarrow0\qquad(X\to\infty).
\tag{7}
\end{equation*}

By differentiation and $f(1)=0$, (6) is equivalent to $\varphi=0$ on $[\log d,\infty)$. Since $h'$ and $c$ lie in $[\mu,H]$, we have $L_\varphi:=\sup_x|\varphi'(x)|\le H-\mu$ independently of (6) and (7). The residual itself may be unbounded at minus infinity. As shown after the proof, (7) is equivalent to regular variation of $z\mapsto\exp(f'(z))$ at zero with index $c$.

A sufficient condition for vanishing oscillation is that $\sup_t\int_{-U-1}^{-U}|g_t'(\tau)|\,d\tau\to0$. This follows either from a common integrable derivative envelope on $I_-$ or from $\sup_t|g_t'(u)|\to0$ as $u\to-\infty$. The proof of Theorem 3 does not use the stationarity estimate of \cite{K}.

\textbf{Proof. Necessity of (6).} Assume $\Omega(U)\to0$. Write $\mathcal E_t(\theta)=E_t(-\theta)$ for $\theta\ge0$. The uniform derivative estimate above makes every $\Omega(j)$ finite. Since $\mathcal E_t(0)=0$, for any fixed $D>0$ and $\theta>D$,
\begin{equation*}
\begin{aligned}
\sup_t|\mathcal E_t(\theta)|&\le\sum_{j=0}^{\lfloor\theta\rfloor}\Omega(j)=o(\theta),\\
\sup_{t,\,|l|\le D}|\mathcal E_t(\theta+l)-\mathcal E_t(\theta)|
&\le\lceil D\rceil\sup_{U\ge\theta-D}\Omega(U)=o(1).
\end{aligned}
\end{equation*}
The first limit follows by Cesàro averaging and the second by covering the interval between the arguments by unit intervals.

\textbf{The limiting equation at the endpoint.} Put $\chi=\mathbf{1}_{\{m=0\}}$ and
\begin{equation*}
J_\theta(\kappa,\delta)=
\lambda h(\kappa-a\theta+\delta)+\rho h(\kappa+b\theta+\chi\delta)-h(\kappa).
\end{equation*}
Let $\delta_0(\theta)$ be the unique root in $\delta$ at $\kappa=K_\theta$. The bound $\partial_\delta J_\theta\ge\lambda\mu$ gives existence and uniqueness, since the function crosses zero between its two infinite limits. The implicit function theorem gives continuity of $\delta_0$. For $w=L^{-1}(L(t)+\delta)$ we have $w/t=d\exp(\delta)/(d-t+t\exp(\delta))$. Hence whenever $t\to0$ and $t\exp(\delta)\to0$,
\begin{equation*}
\left(\log\frac{q_i(w)}{q_i(t)}\right)_{i=-,0,+}
=(\delta,0,\chi\delta)+o(1).
\tag{8}
\end{equation*}
In particular, for fixed $\theta$ the uniform derivative bound keeps $\mathcal E_t(\theta)$ bounded. Using (8) in the score and $Y_0(\theta)\to K_\theta$ shows $J_\theta(K_\theta,\mathcal E_t(\theta))\to0$. Thus $\mathcal E_t(\theta)\to\delta_0(\theta)$ by the lower slope bound. This fixed-$\theta$ convergence uses only the curvature bounds. For each pair $\theta,\theta+l$, take $t\downarrow0$ in the two preceding oscillation bounds before taking any supremum over shifts. Their right sides are independent of $t,l$, so $\delta_0(\theta)=o(\theta)$ and $\sup_{|l|\le D}|\delta_0(\theta+l)-\delta_0(\theta)|=o(1)$.

\textbf{Moving anchors.} Fix $z\ge z_0$. For large $\theta$ choose
\begin{equation*}
t=t_\theta=\begin{cases}
(e^z-d)e^{-a\theta}/\lambda,&z>z_0,\\
e^{-2a\theta},&z=z_0.
\end{cases}
\end{equation*}
Then $Y_0(\theta)\to z$. We claim $\mathcal E_{t_\theta}(\theta)-\delta_0(\theta)\to0$. Fix $s_0>0$ and put $\theta'=\theta-s_0$, keeping the same anchor $t_\theta$. By (5),
\begin{equation*}
0\le Y_0(\theta')-K_{\theta'}
\le \lambda t_\theta e^{a\theta'}/d
\le C_z e^{-as_0},\qquad
C_z=\max\{e^z-d,\lambda\}/d .
\end{equation*}
Here the upper bound uses $\log(1+x)\le x$ for $x\ge0$. By sublinear growth, $t_\theta\exp(\mathcal E_{t_\theta}(\theta'))\to0$. Equation (8) and the $H$-Lipschitz bound on $h$ therefore give
\begin{equation*}
|J_{\theta'}(K_{\theta'},\mathcal E_{t_\theta}(\theta'))|
\le 2HC_z e^{-as_0}+o(1).
\end{equation*}
Divide by $\lambda\mu$ to bound the distance to $\delta_0(\theta')$. Moving both errors back to $\theta$ costs $o(1)$ for each fixed $s_0$. Consequently
\begin{equation*}
\limsup_{\theta\to\infty}|\mathcal E_{t_\theta}(\theta)-\delta_0(\theta)|
\le \frac{2HC_z}{\lambda\mu}e^{-as_0}.
\end{equation*}
Let $s_0\to\infty$. This comparison does not require uniform convergence in the fixed-$\theta$ endpoint limit.

\textbf{Averaging the two translations.} At $\theta$ itself, $t_\theta\exp(\mathcal E_{t_\theta}(\theta))\to0$ by sublinear growth. Applying (8) at this moving anchor and replacing its error by $\delta_0(\theta)$ using the preceding comparison and the Lipschitz bound on $h$ gives
\begin{equation*}
h(z)=\lambda h(z+P_-(\theta))+\rho h(z+P_+(\theta))+o(1),
\quad P_-=-a\theta+\delta_0(\theta),\quad P_+=b\theta+\chi\delta_0(\theta).
\end{equation*}
Subtract the equation at $z_0$. For either $P=P_\pm$ let $c_0$ denote its nonzero linear coefficient $-a$ or $b$, and put $l=(z-z_0)/c_0$. Then $P(\theta+l)=P(\theta)+z-z_0+o(1)$. With $G(\theta)=h(z_0+P(\theta))$, the corresponding difference is $G(\theta+l)-G(\theta)+o(1)$. Choose $\Theta_0$ larger than both absolute shift lengths. For each sign the identity
\begin{equation*}
\int_{\Theta_0}^N [G(\theta+l)-G(\theta)]\,d\theta
=\int_N^{N+l}G(\theta)\,d\theta-\int_{\Theta_0}^{\Theta_0+l}G(\theta)\,d\theta
\end{equation*}
uses oriented integrals, so it also covers $l<0$. The second term is constant. The first is $l\,h(c_0N)+o(N)$ by Lipschitz continuity of $h$ and $P(\theta)=c_0N+o(N)$ uniformly on this bounded shift. Integrate the subtracted equation and divide by $N$. The averaged $o(1)$ terms vanish for each fixed $z$, giving
\begin{equation*}
h(z)-h(z_0)=(z-z_0)c_N+o(1),\qquad
c_N=\lambda\frac{h(-aN)}{-aN}+\rho\frac{h(bN)}{bN}\in[\mu,H].
\end{equation*}
Taking $z=z_0+1$ proves that $c_N$ converges to $c=h(z_0+1)-h(z_0)$. The same sequence occurs for every $z\ge z_0$, so $h(z)-h(z_0)=c(z-z_0)$ throughout that half-line. Since $z_0\le0$ and $h(0)=0$, integration gives (6).

\textbf{Necessity of the tail condition.} Write $\varphi(x)=h(x)-cx$. The continuous function $\Pi(\theta)=K_\theta-a\theta+\delta_0(\theta)$ tends to $-\infty$ since $\delta_0(\theta)=o(\theta)$. For all sufficiently large $\theta$, both $K_\theta$ and $K_\theta+b\theta+\chi\delta_0(\theta)$ lie in $[z_0,\infty)$. The endpoint equation therefore reads
\begin{equation*}
c(\lambda+\rho\chi)\delta_0(\theta)=-\lambda\varphi(\Pi(\theta)).
\tag{9}
\end{equation*}
Take any $x'\le x$ with $0\le x-x'\le1$. For sufficiently negative $x$, choose $\theta$ with $\Pi(\theta)=x$. Every such choice tends to infinity as $x\to-\infty$, by boundedness on compact intervals. Put $l=(x-x')/a$. Uniformly for $0\le l\le1/a$ we have $\Pi(\theta+l)=x'+o(1)$ because $K_\theta$ converges and $\delta_0$ has vanishing change over bounded shifts. Applying (9) at both parameters and using the Lipschitz continuity of $\varphi$ yields $\varphi(x')-\varphi(x)=o(1)$ uniformly. This proves $V(X)\to0$.

\textbf{Sufficiency.} Assume (6) and (7). For $x\le-X<0$, subdivision into intervals of length at most one gives
\begin{equation*}
|\varphi(x)|\le|\varphi(-X)|+\lceil -X-x\rceil V(X).
\end{equation*}
Divide by $|x|$, take $x\to-\infty$ and then $X\to\infty$. Thus $\varphi(x)=o(|x|)$ in the negative tail.

At $w=t$, the linear part of the score cancels and $Y_0,Y_+\ge z_0$. Hence $\Phi(L(t),-\theta)=\lambda\varphi(Y_-(\theta))$. Put $\delta=\mathcal E_t(\theta)$. Since $\Phi_y\ge\mu\lambda$ and $z_0-a\theta\le Y_-\le0$,
\begin{equation*}
|\delta|\le\frac{|\varphi(Y_-(\theta))|}{\mu}
\le\frac1\mu\max_{z_0-a\theta\le x\le0}|\varphi(x)|=o(\theta)
\end{equation*}
uniformly in $t$. The last equality follows by separating a fixed compact interval from the tail where $|\varphi(x)|\le\varepsilon|x|$ for any prescribed $\varepsilon>0$.

Keep $w=L^{-1}(L(t)+\delta)$ fixed as $\theta$ increases to $\theta+\tau$, $0\le\tau\le1$. Write
\begin{equation*}
\xi_i(\tau)=Y_i(\theta+\tau)+\log(q_i(w)/q_i(t)).
\end{equation*}
The logarithmic correction has magnitude at most $|\delta|$, since $dw/dy=W(w)$ gives $|d\log q_i(w)/dy|\le1$. In particular $\xi_+(\tau)\ge z_0+b\theta-|\delta|\ge z_0$ for all sufficiently large $\theta$, uniformly in $t,\tau$. Only the left and middle sites remain.

Put $p_\theta=e^{-a\theta/2}$. Take $\theta$ sufficiently large that $|\delta|\le\min\{a\theta/8,b\theta\}$ for every $t$, as permitted by the uniform sublinear bound.

\textbf{Case $t\ge p_\theta$.} The middle argument satisfies $\xi_0(\tau)\ge\log\lambda+a\theta/2-|\delta|\ge z_0$, so its residual vanishes. By (5), $e^{Y_-}$ decreases by at most $e^{-a\theta}$ over the interval and stays above $\lambda t$. The correction at the left site is fixed. Thus
\begin{equation*}
|\xi_-(\tau)-\xi_-(0)|\le e^{-a\theta}/(\lambda t)\le p_\theta/\lambda .
\end{equation*}
The corresponding residual difference is at most $L_\varphi p_\theta/\lambda$.

\textbf{Case $t<p_\theta$.} Now $w\le2t e^{|\delta|}\le2e^{-3a\theta/8}$ once $p_\theta<d/2$. For large $\theta$, $w,t\le d/2$. Therefore
\begin{equation*}
\left|\log\frac{d-w}{d-t}\right|\le\frac{2(w+t)}d
\le \frac6d e^{-3a\theta/8}.
\end{equation*}
Because $Y_0(\theta+\tau)\ge z_0$ and $\varphi$ vanishes above $z_0$ including the endpoint, both middle residuals are bounded by $6L_\varphi e^{-3a\theta/8}/d$. At the left site (5) gives $e^{Y_-(\theta+\tau)}\le\lambda t+e^{-a\theta}\le2p_\theta$, so
\begin{equation*}
\xi_-(\tau)\le\log 2-3a\theta/8\le-a\theta/4
\end{equation*}
for sufficiently large $\theta$. Since $|X_-'|\le a+b$, the two left arguments differ by at most $a+b$. Subdivision gives a residual difference at most $\lceil a+b\rceil V(a\theta/4)$.

The linear part of the score is unchanged at fixed $w$, since $\sum_i v_iY_i=0$. The initial score is zero. Multiplying the residual differences by the absolute score coefficients and dividing by the lower slope $\mu\lambda$ proves, for all sufficiently large $\theta$,
\begin{equation*}
\sup_{t,\,0\le\tau\le1}|g_t(-\theta-\tau)-g_t(-\theta)|
\le\frac{L_\varphi p_\theta+12L_\varphi e^{-3a\theta/8}/d+
\lambda\lceil a+b\rceil V(a\theta/4)}{\mu\lambda}.
\tag{10}
\end{equation*}
The right side tends to zero. For any pair in $[U,U+1]$, use its smaller member as $\theta$ and the difference as $\tau$. This proves $\Omega(U)\to0$. $\square$

\textbf{Regular variation.} Under the curvature assumptions, (7) is equivalent to regular variation of $z\mapsto\exp(f'(z))$ at zero with index $c$ in the terminology of \cite{BGT}. Indeed for $s>0$,
\begin{equation*}
\log\frac{\exp(f'(sz))}{\exp(f'(z))}-c\log s
=\varphi(\log z+\log s)-\varphi(\log z).
\end{equation*}
By subdivision, (7) makes this tend to zero for each fixed $s$, so the ratio tends to $s^c$. Conversely, pointwise convergence of the right side to zero is uniform for $\log s\in[-1,0]$ by a finite mesh and the common Lipschitz constant $L_\varphi$ in the shift. Taking $\log z$ to be the larger of two arguments in the definition of $V$ gives (7). This equivalence requires no assumption of half-line agreement.

\textbf{Corollary 3.1 (local oscillation and accumulated error).} Fix any geometry in Section 1 and retain the curvature bounds of Theorem 3. The first two assertions are existence statements for smooth generators. The third applies to every generator satisfying (6).

\begin{enumerate}
\item Agreement (6) alone allows $\limsup_{U\to\infty}\Omega(U)>0$.
\item Even $\Omega(U)\to0$ allows $\sup_{0<t<d,\,u\le0}|E_t(u)|=\infty$.
\item Under (6), for each $0<t_0<d$ the error is uniformly bounded over $t_0\le t<d$ and $u\le0$. In particular it is bounded on every fixed negative half-orbit.
\end{enumerate}

\textbf{Proof.} For the first claim, choose a smooth cutoff $\zeta$ equal to one on $(-\infty,\log d-1]$ and zero on $[\log d,\infty)$. Put
\begin{equation*}
\varphi(x)=\eta\zeta(x)\sin x,\qquad
f(z)=\int_1^z(\log y+\varphi(\log y))\,dy,
\end{equation*}
with $\eta>0$ small enough that $\|\varphi'\|_\infty<1$. Then $h(x)=x+\varphi(x)$, the curvature bounds hold, and (6) holds with $c=1$.

Use the endpoint root $\delta_0(\theta)$ above. It is bounded because $|J_\theta(K_\theta,0)|\le2\|\varphi\|_\infty$ and the slope is at least $\lambda\mu$. Since $K_\theta\ge\log d$, for all sufficiently large $\theta$ the middle and right perturbations vanish and the left one is sinusoidal. Thus
\begin{equation*}
\delta_0(\theta)=-B_0\sin(K_\theta-a\theta+\delta_0(\theta)),
\qquad B_0=\frac{\eta\lambda}{\lambda+\rho\chi}.
\end{equation*}
The continuous phase $\Pi(\theta)=K_\theta-a\theta+\delta_0(\theta)$ tends to $-\infty$. For each sufficiently large integer $n$ choose $\theta_n$ with $\Pi(\theta_n)=\pi/2-2\pi n$, then $\theta_n'>\theta_n$ with $\Pi(\theta_n')=-\pi/2-2\pi n$. The corresponding root values are $-B_0$ and $B_0$. Since $K_\theta$ is nonincreasing,
\begin{equation*}
a(\theta_n'-\theta_n)=\pi+K_{\theta_n'}-K_{\theta_n}+2B_0\le\pi+2B_0.
\end{equation*}
By fixed-parameter convergence as $t\downarrow0$, the oscillation of $\delta_0$ on $[U,U+1]$ is at most $\Omega(U)$. Covering each of these phase intervals by $N_0=\lceil(\pi+2B_0)/a\rceil$ consecutive unit intervals yields $\limsup_{U\to\infty}\Omega(U)\ge2B_0/N_0$.

For the second claim take $\varphi(x)=\eta\zeta(x)\log(1+x^2)$ with the same cutoff and sufficiently small $\eta>0$. Its derivative is bounded in magnitude by a constant less than one and tends to zero at minus infinity. Thus (6) and (7) hold with $c=1$, so Theorem 3 gives vanishing oscillation. The endpoint relation (9) and $\Pi(\theta)\to-\infty$ imply $\delta_0(\theta)\to-\infty$. Since $\mathcal E_t(\theta)\to\delta_0(\theta)$ for each fixed $\theta$ as $t\downarrow0$, the error is unbounded over anchors and negative tilts.

For the third claim, (6) alone gives
\begin{equation*}
\sup_{\theta\ge0}|\mathcal E_t(\theta)|
\le\frac1\mu\max_{\log(\lambda t)\le x\le0}|\varphi(x)|
\end{equation*}
by the anchor score bound in the sufficiency proof and (5). For $t\ge t_0>0$, the interval $[\log(\lambda t),0]$ lies inside $[\log(\lambda t_0),0]$, so the bound at $t_0$ applies uniformly. Hence any sequence along which the absolute errors diverge in the second example must have $t\to0$. In Theorem 6 the errors are unbounded on every fixed orbit. $\square$

By Theorem 1 the second example has $\Xi_-=\infty$. Proposition 4 gives the opposite separation, with finite $\Xi_-$ but persistent oscillation.

\textbf{Direction of the tilt.} For $m=0$, reflecting the sites exchanges $a,b$ and the two half-orbits while preserving $t$ and $L(t)$. Theorem 3 then applies on either side. For $m>0$, even exact agreement on all positive tilts fails to identify the generator globally \cite[Proposition 4]{K}, as also noted in \cite{J}. The example $f(z)=z\log z+(r-z)_+^2$ is $C^1$ but has no second derivative at $r$. It modifies only ratios below $r$, so it still satisfies (6) when $r\le d$. The following smooth examples impose a weaker positive-side test, a common integrable derivative bound. They differ from KL at ratios above one and violate (6) for every $m>0$.

\textbf{Proposition 4 (bounded variation, oscillation and tilt direction).} Fix any geometry of Section 1. Let $\varphi$ be a nonzero smooth function compactly supported in $(0,\infty)$, with $\|\varphi'\|_\infty<1$. Define $f(z)=\int_1^z(\log y+\varphi(\log y))\,dy$. Its exact solver has finite $\Xi_-$ and $\Xi_+$, yet $\limsup_{U\to\infty}\Omega(U)>0$. In particular no common integrable envelope exists on $I_-$. If $m>0$, there is a common integrable derivative envelope on $I_+$, although (6) fails.

\textbf{Proof.} We have $\mu=1-\|\varphi'\|_\infty>0$ and $H=1+\|\varphi'\|_\infty$. At $y=L(t)$ the linear terms in $\sum v_i(x_i+\varphi(x_i))$ cancel, so $|\Phi(L(t),u)|\le2\|\varphi\|_\infty$. By (3), $\Phi_y\ge\mu\lambda$, hence $|E_t(u)|\le M=2\|\varphi\|_\infty/(\mu\lambda)$. The derivatives of $\log q_i(w)$ in $y$ have absolute value at most one, since $dw/dy=W(w)$. Thus $|x_i-X_i|\le M$ at the root. If $\operatorname{supp}\varphi\subset[\alpha,\gamma]$, implicit differentiation gives
\begin{equation*}
|g_t'(u)|\le\frac{\|\varphi'\|_\infty}{\mu\lambda}
\sum_i |v_i|\,|X_i'(u)|\,\mathbf{1}_{\{X_i(u)\in[\alpha-M,\gamma+M]\}}.
\end{equation*}
Each $X_i$ is convex, hence monotone on at most two pieces. Its variation inside the displayed band is at most $2(\gamma-\alpha+2M)$. Integrating gives a bound $4\|\varphi'\|_\infty(\gamma-\alpha+2M)/(\mu\lambda)$ independent of $t$. Since $h(x)=x+\varphi(x)$ agrees with $x$ for large $x$ but differs somewhere on $x>0$, (6) fails. Theorem 3 therefore gives the asserted positive limsup.

The derivative estimate just obtained works for any compactly supported perturbation with $\|\varphi'\|_\infty<1$, including support below zero. In general $h(x)=x+\varphi(x)-\varphi(0)$, and the constant cancels because $\sum_i v_i=0$. For $m>0$ we have $r>0$. As $u\to+\infty$, $X_0(u)\ge bu+\log r$ and $X_-(u)=X_0(u)+au$. Uniformly in $t$, these arguments eventually leave the enlarged support band. The rightmost term satisfies
\begin{equation*}
|X_+'(u)|=b-\mathbb E_p s\le(a+b)(1-p_+)\le(a+b)e^{-bu}/r.
\end{equation*}
Consequently, for all sufficiently large $u$,
\begin{equation*}
|g_t'(u)|\le\frac{\rho(a+b)\|\varphi'\|_\infty}{r\mu\lambda}e^{-bu}.
\end{equation*}
The uniform bound at the start of Section 3 covers the remaining compact interval. $\square$

\textbf{Proposition 5 (sharp endpoint under two-sided envelopes).} For every geometry in Section 1 and every $0<d'<d$, there is a smooth strictly convex example with a common integrable derivative envelope on the entire real line for which (6) fails on $[d',\infty)$.

\textbf{Proof.} Use the construction of Proposition 4 with a nonzero smooth perturbation supported in
\begin{equation*}
(\log\max\{d',\lambda d,\rho d\},\log d)
\end{equation*}
and $\|\varphi'\|_\infty<1$. At $w=t$ the score arguments are $Y_i(\theta)$. By (5), $Y_0,Y_+\ge\log d$ and $e^{Y_-}\le\lambda d+e^{-a\theta}$. For all sufficiently large $\theta$ the three arguments avoid the support uniformly in $t$. The score at $w=t$ is then zero, so uniqueness gives $g_t(-\theta)=L(t)$. If $m=0$, reflection gives the same conclusion on the other side by the support restriction involving $\rho d$.

For $m>0$ the positive-side estimate in the proof of Proposition 4 applies to this compactly supported perturbation. Thus a single integrable envelope covers both sides. Equality on $[d',\infty)$ would force $h(x)=cx$ there in log coordinates, with $c=1$ by the unperturbed upper tail, contradicting the choice of $\varphi$. $\square$

\section{Uniformly small derivatives and unbounded error}

The log-periodic mechanism in \cite[Theorem 8]{K} concerns objective gaps. Here we choose one frequency for both tilt directions and estimate the motion of the optimizer itself. Put $A_0=a+b$, $k_-=a$, $k_+=b$ and choose
\begin{equation*}
\nu=\min\left\{1,\frac{\pi}{2\max\{\log(A_0/a),\log(A_0/b)\}}\right\}.
\end{equation*}
For $0<\epsilon<1$ define
\begin{equation*}
\psi(x)=\tfrac12 x\sin\big(\tfrac{\nu}{2}\log(1+x^2)\big),\qquad
h_\epsilon(x)=x+\epsilon\psi(x),\qquad
f_\epsilon(z)=\int_1^z h_\epsilon(\log y)\,dy.
\end{equation*}
Writing $\vartheta=(\nu/2)\log(1+x^2)$ gives $2\psi'=\sin\vartheta+\nu x^2\cos\vartheta/(1+x^2)$. By Cauchy–Schwarz, $|\psi'|\le\sqrt{1+\nu^2}/2\le1/\sqrt2<1$. Thus $1-\epsilon\le zf_\epsilon''(z)\le1+\epsilon$.

\textbf{Theorem 6 (linear growth on every orbit).} For any fixed geometry of Section 1 the exact solver of $D_{f_\epsilon}$ satisfies
\begin{equation*}
\sup_{t,u}|g_t'(u)|\le\frac{\sqrt2\,\epsilon A_0}{(1-\epsilon)\lambda}.
\end{equation*}
With $\theta_n=\exp(2\pi n/\nu)/A_0$, for both signs and every fixed $0<t<d$,
\begin{equation*}
\liminf_{n\to\infty}\frac{|E_t(\pm\theta_n)|}{\theta_n}
\ge\frac{\epsilon k_\pm}{2(1+\epsilon)}
\sin\big(\nu\log(A_0/k_\pm)\big)>0.
\end{equation*}

\textbf{Proof.} The linear part of $\Phi_u$ cancels by $\sum_i v_i X_i'=0$. The remaining part has magnitude at most $\epsilon\sum_i|v_i||X_i'|/\sqrt2\le\sqrt2\,\epsilon A_0$. Divide by $\Phi_y\ge(1-\epsilon)\lambda$. At $w=t$ the linear part of $\Phi$ also cancels. For fixed $t$, the triples $X_i$ at $-\theta$ and $+\theta$ are respectively
\begin{equation*}
(0,a\theta,A_0\theta)+O_t(1),\qquad
(A_0\theta,b\theta,0)+O_t(1),
\end{equation*}
by factoring the dominant exponential out of the normalizer. For $k>0$,
\begin{equation*}
\frac{\psi(k\theta+O_t(1))}{\theta}
=\frac{k}{2}\sin(\nu\log(k\theta))+o(1).
\end{equation*}
Since $\rho A_0=a$ and $\lambda A_0=b$, we obtain
\begin{equation*}
\frac{\Phi(L(t),\pm\theta)}{\theta}
=\frac{\epsilon k_\pm}{2}
\left[\sin(\nu\log(A_0\theta))-\sin(\nu\log(k_\pm\theta))\right]+o(1).
\end{equation*}
At $\theta_n$ the bracket is $\sin(\nu\log(A_0/k_\pm))$, whose argument lies in $(0,\pi/2]$. Use $|\Phi(L(t),u)|\le(1+\epsilon)|E_t(u)|$ from (3). $\square$

The linear growth order in Section 2 is therefore optimal. The same sequence works for every anchor, although the asymptotic remainder need not be uniform in $t$.

For the chosen frequency the example also has unbounded normalized generator error for any choice of linear and KL coefficients. To see this, write $z=e^x$ and substitute $y=e^{x-\tau}$ in the defining integral. For $x>0$,
\begin{equation*}
e^{-x}f_\epsilon(e^x)=\int_0^x e^{-\tau}h_\epsilon(x-\tau)\,d\tau=h_\epsilon(x)+O(1)
\end{equation*}
by the Lipschitz bound and the exponentially small omitted tail. Dividing by $x$ leaves distinct limits along $\nu\log x=2\pi n\pm\pi/2$. A generator within $O(|z-1|)$ of a scaled KL plus an affine term would have a single limit.

\textbf{Symmetric specialization for the numerical check.} For $s=(-1,0,1)$, $m=0$, we have $\nu=1$, $\Phi_y\ge1-\epsilon$ since the curvature sum in (3) is exactly $L'(w)$, and $\sum_i|v_i||X_i'|=1+|\mathbb E_p s|\le2$. Thus $\sup|g_t'|\le\sqrt2\,\epsilon/(1-\epsilon)$. For the alternative sequence $u_n=\exp(2\pi n)$ the same score calculation gives $\Phi(L(t),\pm u_n)/u_n\to(\epsilon/2)\sin(\log 2)$.

\textbf{Numerical check.} With $t=1/2$, $\epsilon=0.01$, set $Z_n=\Phi(0,u_n)/u_n$ and $Z_\infty=0.005\sin(\log 2)$. Brent's method on $[-u_n,u_n]$ gives the following values.

\begin{center}\small\begin{tabular}{rrrr}\toprule
$n$ & $Z_n$ & $g_t(u_n)/u_n$ & Absolute deviation of $Z_n$ from $Z_\infty$ \\
\midrule
$1$ & $0.00319531$ & $-0.00317586$ & $5.01\mathrm{e}{-}07$ \\
$2$ & $0.00319481$ & $-0.00317958$ & $9.79\mathrm{e}{-}10$ \\
$3$ & $0.00319481$ & $-0.00317958$ & $1.83\mathrm{e}{-}12$ \\
\bottomrule\end{tabular}\end{center}

The left-site probability is of order $\exp(-2u_n)$ and already underflows in binary64 at $n=1$. The appendix works in log coordinates.

\section{Family restriction and optimization near the endpoints}

Retain $f\in C^2(0,\infty)$ and $f(1)=0$. In this section only $zf''(z)\ge\mu>0$ is needed. The lower bound in (3) still guarantees a unique interior optimum. For a nonempty available set $\mathcal A_p\subset(0,d)$ and $t_R\in\mathcal A_p$, write
\begin{equation*}
\eta_{\rm fam}(p)=\inf_{w\in\mathcal A_p}F_p(w)-F_p(t_S),\qquad
\eta_{\rm opt}(p)=F_p(t_R)-\inf_{w\in\mathcal A_p}F_p(w).
\end{equation*}
Their sum $\Delta_p$ is the objective gap at the returned law. Unlike the gap at the KL projection in \cite[Proposition 6]{K}, this quantity measures approximation to the optimum of $F_p$.

\textbf{Proposition 7 (residual and objective gaps).} Put $b_0=|L(t_R)-L(t_S)|$. Then
\begin{equation*}
b_0\le\frac{|F_p'(t_R)|}{\mu\lambda},\qquad
F_p'(t_R)=\sum_i v_i f'(q_i(t_R)/p_i).
\tag{11}
\end{equation*}
Alternatively, for $B\ge0$, either of the following conditions implies $b_0\le B$:
\begin{equation*}
\begin{aligned}
\Delta_p&\le\mu\lambda W(t_S)[1-(1+B)e^{-B}],\\
\Delta_p&\le\mu\lambda W(t_R)[B-1+e^{-B}].
\end{aligned}
\tag{12}
\end{equation*}

\textbf{Proof.} Integrate $F_p''\ge\mu\lambda L'$ from the smaller to the larger parameter using $F_p'(t_S)=0$ to get (11). Another integration gives, in either ordering,
\begin{equation*}
\Delta_p\ge\mu\lambda\int_{t_S}^{t_R}(L(w)-L(t_S))\,dw.
\end{equation*}
Set $y_0=L(t_S)$ and $\sigma(y)=(1+e^{-y})^{-1}$. The integral equals $d\int_0^{b_0}\tau\sigma'(y_0\pm\tau)\,d\tau$, with sign chosen toward $t_R$. Since $|(\log\sigma')'|=|1-2\sigma|\le1$ and $d\sigma'(L(w))=W(w)$, comparison from the two endpoints gives the respective lower bounds
\begin{equation*}
\begin{aligned}
W(t_S)\int_0^{b_0}\tau e^{-\tau}\,d\tau&=W(t_S)[1-(1+b_0)e^{-b_0}],\\
W(t_R)\int_0^{b_0}\tau e^{-(b_0-\tau)}\,d\tau&=W(t_R)[b_0-1+e^{-b_0}].
\end{aligned}
\end{equation*}
Both brackets are strictly increasing on $[0,\infty)$, proving (12). $\square$

For known $f$ and $\mu$, (11) uses only $p$ and the returned solution. The second line of (12) avoids the unknown weight at $t_S$ but still requires a bound on the objective gap. Certifying $b_0\le B$ uniformly over the references in (4) establishes that hypothesis alone. Proposition 2 additionally requires the upper curvature bound and the stated anchor and variation assumptions on $R$.

For a fixed test with both parameters in $[\varrho,d-\varrho]$, $0<\varrho<d/2$, the simpler bound
\begin{equation*}
|L(t_R)-L(t_S)|\le\frac d{\varrho(d-\varrho)}\sqrt{2d\Delta_p/\mu}
\end{equation*}
follows from $F_p''\ge\mu/(d-w)\ge\mu/d$ and the maximum of $L'$ on this interval. No such fixed trimming covers (4). At $p=q(t)$ the optimum is $t$, and continuity as $u\uparrow0$ keeps the optimum below $\varrho$ for small negative tilts whenever $t<\varrho$.

\section{Finite tests and a benchmark}

At a designed input $T_{u_j}q(t)$ the label $L(t)$ is known. Record $E_t(u_j)$ directly. If a finite grid $\{u_j\}\subset I$ in an interval $I$ has covering radius $h_I=\sup_{u\in I}\min_j|u-u_j|$ and $g_t$ is known to be $M_t$-Lipschitz there, comparison with a nearest grid point yields
\begin{equation*}
\sup_{u\in I}|E_t(u)|\le\max_j|E_t(u_j)|+M_t h_I.
\end{equation*}
This controls only the tested orbit and interval. Finite samples alone cannot establish the hypotheses of Proposition 2 over all anchors and unbounded negative tilts.

For a feasible amortized solver $q(d\sigma(\widehat y(p)))$, the labels allow direct squared-error training. An optional consistency penalty compares outputs along the edge set $\mathcal A_{\rm edge}$ of a connected graph of tilts including $u_0=0$. Writing $y_j=\widehat y(T_{u_j}q(t))$, consider
\begin{equation*}
\mathcal L=(y_0-L(t))^2+\omega\sum_{\{i,j\}\in\mathcal A_{\rm edge}}(y_i-y_j)^2,\qquad\omega>0.
\end{equation*}
Telescoping along a simple path of $k$ edges from zero and applying weighted Cauchy–Schwarz gives $|y_j-L(t)|\le\sqrt{1+k/\omega}\sqrt{\mathcal L}$. A constant output satisfies the edge tests alone. We have no empirical comparison with direct supervision.

\textbf{Inclusive KL benchmark.} For $s=(-1,0,1)$ and $m=0$, minimizing $D_{\rm KL}(p\Vert q(w))$ gives $w=p_-+p_+$ by differentiation of the cross-entropy. At $p=T_u q(t)$,
\begin{equation*}
w=\frac{t\cosh u}{1-t+t\cosh u},\qquad
E_t(u)=\log\cosh u,\qquad g_t'(u)=\tanh u.
\end{equation*}
The anchor derivative vanishes and the global derivative bound is one. Here $f(z)=-\log z$ has $zf''(z)=1/z$, outside the upper curvature bound. Theorem 6 gives unbounded error even with bounded curvature and arbitrarily small uniform sensitivity.

\section*{Appendix. Numerical reproduction}

Tested with Python 3.12.16, NumPy 2.3.5 and SciPy 1.17.0.

\begingroup\small\begin{verbatim}
import numpy as np
from scipy.optimize import brentq

t, eps = 0.5, 0.01
limit = eps/2 * np.sin(np.log(2))
def h(x):
    return x + eps/2*x*np.sin(np.log(np.hypot(1, x)))

for n in (1, 2, 3):
    u = np.exp(2*np.pi*n)
    kappa = np.logaddexp(np.log1p(-t), np.log(t/2)+np.logaddexp(u, -u))
    def score(y):
        outer = kappa - np.log(t) - np.logaddexp(0, -y)
        middle = kappa - np.log1p(-t) - np.logaddexp(0, y)
        return (h(outer+u) + h(outer-u))/2 - h(middle)
    ratio = score(0)/u
    root = brentq(score, -u, u)
    print(n, f"{ratio:.8f} {root/u:.8f} {abs(ratio-limit):.2e}")
\end{verbatim}\endgroup

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the initial arguments, drafted and revised the manuscript, and implemented and reran the numerical check. Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro reviewed seven successive drafts. The Claude reports proposed, among other changes, the orbit variation criterion, rigidity under decay of variation on unit intervals, one-sided endpoint sharpness, the general three-point oscillatory construction and the residual and gap estimates. The third Claude report proposed the counterexample to the sufficiency of (6) alone and the positive-side result for noncentral means. The second Gemini report raised the question of two-sided rigidity. ChatGPT developed the original variation estimate in Proposition 4, the oscillation formulation and translation argument in Theorem 3, the two-sided sharpness example and the simultaneous choice of frequency and sequence in Theorem 6. ChatGPT derived the explicit lower bound on the limiting upper oscillation in the sinusoidal example. The fourth Claude report proposed the necessary and sufficient conditions in Theorem 3, the main steps of their proof and the logarithmic example in Corollary 3.1. ChatGPT revised the proof using bounded shifts for necessity and a subsequence argument for sufficiency, and established the unbounded-error claim in that corollary. The fifth Claude report suggested the fixed-orbit bound and the regular variation interpretation. ChatGPT rechecked both directions of Theorem 3, derived the direct uniform estimates and the common slope limit, and supplied the finite-net argument for regular variation. The sixth Claude report identified the overlap with \cite[Theorem 1]{KI2} and suggested stating the fixed-orbit bound explicitly in Corollary 3.1.
\end{document}